\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}

\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\poly}{poly}

\begin{document}

\title{On counting satisfying assignments via polynomial separation}
\author{Scott Duke Kominers%
  \thanks{%
    \textsc{Harvard Business School; Department of Economics and Center
    of Mathematical Sciences and Applications, Harvard University; and
    a16z Frontier Research.}
    This note was developed in the process of navigating, reading, and
    attempting to distill the arguments in~\cite{OAI} with the assistance
    of GPT-6 Astra and Claude Opus 5.5 (accessed in part via Poe with the
    support of Quora, where I am an advisor).
    \textit{This draft is highly preliminary and heavily LLMathed; I
    expect to refine it further.}
    I thank Ittai Abraham, Quang Dao, Joachim Neu, Tim Roughgarden,
    Justin Thaler, and Kai Zhe Zheng for helpful comments.
    This work was conducted while I was visiting the Technological
    Innovation, Entrepreneurship, and Strategic Management (TIES) Group
    at the MIT Sloan School of Management; I greatly appreciate their
    hospitality.
  }%
}
\date{Preliminary Version -- October 26, 2026}

\maketitle

The number of satisfying assignments of a formula in conjunctive normal
form is a sum of products of clause indicators. If the variables were
partitioned into small groups and each indicator depended on just one
group, this sum would factor into local sums, each computed by
enumerating assignments to one group. The algorithm of OpenAI's
\emph{The Exponential Time Hypothesis is false}~\cite{OAI} obtains such a
factorization after deforming the inputs and fixing the values of
certain integer linear forms. Low-degree polynomial interpolation then
recovers the original count. We give a qualitative exposition of the
construction, separating the general counting procedure from the
particular construction that supplies its input.

For every fixed clause width $k \ge 2$, the OpenAI paper gives an
exact-counting algorithm with time bound
$(n+m)^{O_k(1)} 2^{O_k(n\log\log n/\sqrt{\log n})}$
and polynomial space~\cite[Theorem~1.1]{OAI}, which is quantitatively
stronger than Theorem~\ref{thm:main} below.
Our recovery procedure and swap construction follow the ideas
of~\cite[Sections~3--4]{OAI}.
For the qualitative result, we use cyclic balancing of finitely many
label types and exploit the two-group support of each exceptional basis
vector; these replace the estimates in~\cite[Lemma~4.5]{OAI}
and~\cite[equation~(4.16)]{OAI}, respectively.

\section{Statements and proof strategy}\label{sec:intro}

Throughout, a \emph{$3$-CNF} is a conjunction of clauses containing at
most three literals, and $n$ counts all declared variables, including
unused ones. \emph{Time} means deterministic bit complexity. Polynomial
exponents in time and space bounds are absolute, independent of the
fixed parameters; implicit multiplicative constants may depend on
parameters indicated by subscripts. We write $[a] = \{1,\ldots,a\}$ for
a nonnegative integer $a$.

\begin{theorem}\label{thm:main}
For every $\varepsilon > 0$, satisfiability of a $3$-CNF on $n$ variables
with $m$ clauses can be decided in time
$O_\varepsilon(2^{\varepsilon n}(n+m)^{O(1)})$ and polynomial space.
\end{theorem}

Here $\varepsilon$ is fixed independently of the input size. The implicit
constant may depend on $\varepsilon$, so the statement does not give a
running-time bound for an arbitrary choice
$\varepsilon = \varepsilon(n) \to 0$.
Arbitrarily small fixed positive exponential rates suffice to contradict
the Exponential Time Hypothesis of Impagliazzo and Paturi~\cite{IP},
which asserts that for some $\delta > 0$ there is no deterministic
$O(2^{\delta n}(n+m)^{O(1)})$-time algorithm for $3$-SAT.
The algorithmic statement we prove is the following counting result.

\begin{theorem}\label{thm:bounded}
For every $b \ge 1$ and $\alpha > 0$, the number of satisfying assignments
of a $3$-CNF on $n$ variables with $m$ clauses, in which each variable
occurs at most $b$ times, can be computed in time
$O_{b,\alpha}(2^{\alpha n}\poly(n+m))$ and polynomial space.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:bounded}]
The sparsification lemma~\cite{IPZ}, in the bounded-occurrence
formulation stated in~\cite[Lemma~1]{CIP}, expresses the input as a
disjunction of at most $2^{\sigma n}$ $3$-CNFs on the same variables,
each with occurrence bound $b_\sigma$. Unused variables can be retained
as declared variables. After removing duplicate clauses, the input has
$O(n^3)$ clauses. For fixed $\sigma$, sparsification takes
$2^{\sigma n} n^{O_\sigma(1)}$ time; depth-first traversal generates its
leaves one at a time in polynomial space. Take
$\sigma = \varepsilon/3$ and count each formula at rate
$\alpha = \varepsilon/3$. The original formula is satisfiable exactly
when one of these counts is positive. The combined time is
$2^{2\varepsilon n/3} n^{O_\varepsilon(1)}$, in addition to
polynomial-time input preprocessing. The unused $\varepsilon n/3$ in the
exponent absorbs the parameter-dependent polynomial in $n$. Processing
the formulas sequentially gives the asserted bounds.
\end{proof}

To apply the counting procedure, we express the formula algebraically:
Remove tautological clauses and repeated literals, retaining unused
variables. An empty clause gives count $0$; if no clauses remain, the
count is $2^n$. This preprocessing takes polynomial time in $n+m$.
If no empty clause is present, the occurrence bound implies that at most
$bn$ clauses remain, so the subsequent counting algorithm has polynomial
factors in $n$ alone.
For each remaining clause $e$, let $I_e \subseteq [n]$ be its set of
variables. For $v \in I_e$, put $\ell_{ev}(y) = y$ for a positive literal
and $\ell_{ev}(y) = 1-y$ for a negative literal. The polynomial
\[
  \Phi_e((y_{ev})_{v \in I_e})
  = 1 - \prod_{v \in I_e}(1-\ell_{ev}(y_{ev}))
\]
is $1$ on assignments satisfying clause $e$ and $0$ on the others.
Thus the desired count is
\[
  \sum_{x \in \{0,1\}^n}
  \prod_e \Phi_e((x_v)_{v \in I_e}).
\]

Each occurrence of $x_v$ in clause $e$ is replaced by its own form
$L_{ev}(T,x)$, linear in $x$ and polynomial in $T$, with
$L_{ev}(0,x) = x_v$. At each of $Q$ designated points $T = t$, fixing a
few integer linear forms (\emph{measurements}) makes every clause depend
only on variables in one small group. The count then factors into local
sums. Section~\ref{sec:recovery} shows how Taylor coefficients at these
points reduce to such sums, so Hermite interpolation recovers the value
at $T = 0$. Sections~\ref{sec:balance}--\ref{sec:construction} construct
the forms by writing the identity operator as a sum of terms that use
variables outside their assigned groups at only a few designated points,
plus an exact remainder whose value on an assignment is determined by
measurements. Factors $1-T/t$ cancel each term at those points. The
number of vanishing factors bounds the degree, and hence the Taylor order
required for recovery. Assignments remain Boolean, although the deformed
inputs need not be.

\section{Separated deformations and recovery}\label{sec:recovery}

We work with a general finite family of factors, indexed by $e$.
For each factor, let $I_e \subseteq [n]$ and let
$F_e \in \Q[(y_{ev})_{v \in I_e}]$ be a nonzero polynomial, supplied as a
list of monomials and rational coefficients. Write
\[
  Z_F = \sum_{x \in \{0,1\}^n}
  \prod_e F_e((x_v)_{v \in I_e}),
  \qquad
  M = \sum_e \deg F_e.
\]
A zero factor gives $Z_F = 0$ and is handled separately. For clause
indicators, $M = \sum_e |I_e| \le bn$ when the occurrence bound is $b$.

\begin{definition}\label{def:sep}
Let $\rho,w,\mu$ be nonnegative integers and $Q,B$ positive integers.
A \emph{separated deformation} of $(F_e)$ with parameters
$(\rho,Q,w,\mu,B)$ consists of forms
\[
  L_{ev}(T,x) = \sum_{i=1}^n \lambda_{evi}(T)x_i,
  \qquad
  \lambda_{evi} \in \Q[T],
  \quad
  \deg \lambda_{evi} \le \rho,
\]
with $L_{ev}(0,x) = x_v$, and the following data at each of $Q$ distinct
designated rational points $t$:
\begin{enumerate}
  \item
    a finite indexed family of disjoint groups $\mathcal V_{t,g}$,
    $g \in \mathcal G_t$, with union $[n]$ and sizes at most $w$,
    allowing empty groups, and an assigned group
    $g_t(e) \in \mathcal G_t$ for each factor;
  \item
    integer linear forms $m_{t,1},\ldots,m_{t,\mu_t}$ in $x$, called
    \emph{measurements}, where $\mu_t \le \mu$, each supported in one
    group (that is, with zero coefficients outside that group) and taking
    values in $[-B,B]$ on the Boolean cube;
  \item
    separation: if $x,x' \in \{0,1\}^n$ agree on
    $\mathcal V_{t,g_t(e)}$ and have the same measurement values, then
    $L_{ev}(t,x) = L_{ev}(t,x')$ for every $v \in I_e$.
\end{enumerate}
The groups, factor assignments, and measurements may depend on $t$.
\end{definition}

The algorithm enumerates measurement values. Once they are fixed, each
factor depends only on its assigned group, although the forms $L_{ev}$
may initially involve variables anywhere in $[n]$.

All data are listed explicitly, with sparse encodings permitted. Let $N$
be their total binary encoding length plus $n+M+\rho+Q$.

\subsection{The recovery algorithm}

Suppose a separated deformation is given. Define
\[
  H(T) = \sum_{x \in \{0,1\}^n}
  \prod_e F_e((L_{ev}(T,x))_{v \in I_e}).
\]
Then $H(0) = Z_F$ and $\deg H \le M\rho$. The values at the $Q$
designated points need not determine $H$, but its Taylor coefficients
through order $q = \lfloor M\rho/Q \rfloor$ at each point do, since
$M\rho < Q(q+1)$. We retain only these orders, performing computations
in $\mathcal T = \Q[z]/(z^{q+1})$.

To recover Taylor coefficients, we keep $x$ in the base inputs
$L_{ev}(t,x)$ and introduce auxiliary variables $X$ in the perturbations
$L_{ev}(t+z,X)-L_{ev}(t,X)$. Setting $X = x$ restores the desired inputs;
setting $X$ to a fixed Boolean vector instead makes the perturbations
independent of $x$, preserving separation. Each auxiliary variable
brings a factor of $z$, so each monomial in the order-$j$ coefficient
involves at most $j$ auxiliary variables.
The proof below shows how inclusion--exclusion converts this observation
into local sums with at most $j$ original variables fixed to $1$.

The local routine takes a designated point $t$, a set $J \subseteq [n]$,
and shifts $c = (c_{ev})$ in $\mathcal T$, independent of $x$. It computes
\begin{equation}\label{eq:local-sum}
  \mathcal S_t(J,c)
  =
  \sum_{\substack{x \in \{0,1\}^n\\x_i=1\ (i \in J)}}
  \prod_e F_e((L_{ev}(t,x)+c_{ev})_{v \in I_e}).
\end{equation}
Assign each measurement to a group containing its support. Enumerate
$\beta = (\beta_1,\ldots,\beta_{\mu_t})
\in \{-B,\ldots,B\}^{\mu_t}$, where $\beta_j$ is the proposed value of
$m_{t,j}$. A group assignment is \emph{compatible with $\beta$} if it
realizes every measurement assigned to that group. Initialize a running
sum to zero, and for each $\beta$:
\begin{enumerate}
  \item
    Enumerate assignments to each group $\mathcal V_{t,g}$ and retain a
    compatible representative $\xi_g^\ast$, without imposing the
    constraints $x_i = 1$. If any group has no compatible assignment,
    discard $\beta$.
  \item
    For each group, enumerate its compatible assignments $\xi$
    satisfying $\xi_i = 1$ for $i \in J \cap \mathcal V_{t,g}$.
    Let $y^{g,\xi}$ combine $\xi$ with the representatives in the other
    groups, and compute
    \[
      Z_g(\beta)
      =
      \sum_{\substack{\xi\text{ compatible with }\beta\\
                      \xi_i=1\ (i \in J \cap \mathcal V_{t,g})}}
      \prod_{e:g_t(e)=g}
      F_e((L_{ev}(t,y^{g,\xi})+c_{ev})_{v \in I_e}).
    \]
    The representatives provide values outside the current group;
    separation makes their choice irrelevant to the factors assigned to
    this group. They need not satisfy the constraints in the other
    groups: those constraints are imposed when computing the other
    local sums.
  \item
    Add $\prod_g Z_g(\beta)$ to the running sum.
\end{enumerate}
Return the running sum. An empty product is $1$, so a group assigned no
factors still contributes its number of compatible assignments
satisfying the constraints.

For recovery, evaluations at indicator vectors determine the auxiliary
multilinear coefficients by inclusion--exclusion. Write $\ind_U$ for
the indicator vector of $U \subseteq [n]$ and proceed as follows.
\begin{enumerate}
  \item
    At each designated point $t$, initialize $H_t(z) = 0$ in
    $\mathcal T$. For every $E \subseteq [n]$ with $|E| \le q$ and every
    $U \subseteq E$, form
    \[
      c^{t,U}_{ev}(z)
      = L_{ev}(t+z,\ind_U)-L_{ev}(t,\ind_U)
      \quad\text{in }\mathcal T
    \]
    and add $(-1)^{|E|-|U|}\mathcal S_t(E,c^{t,U})$ to $H_t(z)$.
  \item
    By Hermite interpolation, find the unique polynomial $\widetilde H$
    of degree less than $Q(q+1)$ satisfying
    \[
      \widetilde H(t+z) \equiv H_t(z) \pmod{z^{q+1}}
      \qquad\text{at every designated point }t.
    \]
  \item
    Return $\widetilde H(0)$.
\end{enumerate}
Process the measurement tuples and pairs $(E,U)$ sequentially, retaining
the Taylor coefficient arrays for interpolation.

\subsection{Correctness and cost}

We verify the local routine and the recovery step in turn, then bound
the arithmetic cost and storage.

\begin{lemma}\label{lem:recovery}
Suppose a separated deformation of $(F_e)$ with parameters
$(\rho,Q,w,\mu,B)$ is given. Put $M = \sum_e \deg F_e$ and
$q = \lfloor M\rho/Q \rfloor$, and let $N$ be the binary encoding length
of the factors and deformation data plus $n+M+\rho+Q$.
The recovery algorithm returns
$Z_F = \sum_{x \in \{0,1\}^n}\prod_e F_e((x_v)_{v \in I_e})$
in time
\begin{equation}\label{eq:recovery-cost}
  \poly(N)\,2^w(2B+1)^\mu
  \sum_{j=0}^{\min(q,n)} \binom{n}{j}2^j
\end{equation}
and polynomial space in $N$.
\end{lemma}

\begin{proof}
Fix $t$ and a feasible measurement tuple $\beta$. Since each measurement
is supported in its assigned group, the compatible assignments
satisfying $x_i = 1$ for $i \in J$ form a Cartesian product. Separation
makes each shifted factor depend only on its assigned group and on
$\beta$. Thus the product of the local sums $Z_g(\beta)$ is exactly the
contribution of $\beta$ to~\eqref{eq:local-sum}. Summing over $\beta$
proves correctness of the local routine.

For the recovery step, introduce auxiliary variables
$X = (X_1,\ldots,X_n)$ and put
\[
  G_x(X,z)
  =
  \prod_e F_e\Bigl(
    (L_{ev}(t,x)+L_{ev}(t+z,X)-L_{ev}(t,X))_{v \in I_e}
  \Bigr)
  \quad\text{in }\mathcal T[X].
\]
At $X = x$ the inputs become $L_{ev}(t+z,x)$, so
$\sum_x G_x(x,z) = H(t+z)$. Each correction is linear in $X$ and
divisible by $z$. Consequently the coefficient $[z^j]G_x$ has
$X$-degree at most $j$.

Reduce $G_x$ modulo $X_i^2-X_i$ for every $i$, obtaining a multilinear
polynomial $\overline G_x$ with the same Boolean values. Write
\[
  \overline G_x(X,z)
  = \sum_{E \subseteq [n]} g_{x,E}(z)\prod_{i \in E}X_i.
\]
The degree bound implies $g_{x,E} = 0$ for $|E| > q$. At $X = \ind_U$,
only monomials indexed by subsets of $U$ survive, so
$G_x(\ind_U,z) = \sum_{E \subseteq U}g_{x,E}(z)$. Inverting these subset
sums by inclusion--exclusion gives
\[
  g_{x,E}(z)
  = \sum_{U \subseteq E}(-1)^{|E|-|U|}G_x(\ind_U,z).
\]
For Boolean $x$ we have
\[
  G_x(x,z)
  = \sum_{|E| \le q}g_{x,E}(z)\prod_{i \in E}x_i.
\]
The monomial on the right is $1$ exactly when $x_i = 1$ for every
$i \in E$. Moreover,
\[
  G_x(\ind_U,z)
  = \prod_e F_e((L_{ev}(t,x)+c^{t,U}_{ev}(z))_{v \in I_e}).
\]
The shifts $c^{t,U}_{ev}(z)$ are independent of $x$, so fixing the
measurements still separates these factors. Summing over $x$ and
substituting the coefficient formula therefore yields
\begin{equation}\label{eq:taylor-recovery}
  H(t+z)
  =
  \sum_{\substack{E \subseteq [n]\\|E| \le q}}
  \sum_{U \subseteq E}(-1)^{|E|-|U|}
  \mathcal S_t(E,c^{t,U})
  = H_t(z)
  \quad\text{in }\mathcal T.
\end{equation}
Both $H$ and $\widetilde H$ have degree less than $Q(q+1)$, and their
difference is divisible by $(T-t)^{q+1}$ at each of the $Q$ distinct
designated points. It must therefore be zero. This is the uniqueness
step in Hermite interpolation~\cite[Chapter~5]{vzGG}, and proves that
the algorithm returns $H(0) = Z_F$.

Each enumeration of a group examines at most $2^w$ assignments, and
there are at most $(2B+1)^\mu$ measurement tuples. Each call to the local
routine uses $2^w(2B+1)^\mu\poly(N)$ arithmetic operations. There are
$\sum_{j=0}^{\min(q,n)}\binom{n}{j}2^j$ pairs $(E,U)$ at each point;
the number $Q$ of points is included in $N$. This proves the operation
bound in~\eqref{eq:recovery-cost}.

The numerical terms added to the encoding length in $N$ bound the
degrees and coefficient-array sizes polynomially. The operands also
have polynomial bit length in $N$: the shifts are obtained from the
input polynomials. A common denominator for the input data, raised to
a polynomially bounded power, clears the denominators in the truncated
evaluations; their numerators also have polynomial bit length.
Summation adds at most the logarithm of the number of terms, again
polynomial in $N$. The Hermite system has polynomial dimension and entry
bit length, so exact rational linear algebra has polynomial bit cost.
Sequential enumeration stores only the current assignments,
representatives, running sums, and coefficient arrays, using polynomial
space.
\end{proof}

The three nonpolynomial factors in~\eqref{eq:recovery-cost} account for
local enumeration, measurement values, and Taylor recovery. The following
criterion bounds their combined exponential rate.

\begin{corollary}\label{cor:rate}
Fix $b \ge 1$. Suppose that for every $\delta \in (0,1]$ one can
construct a separated deformation of the clause indicators of each
preprocessed $3$-CNF with occurrence bound $b$, at least one clause, and
no empty clause, in time $O_{b,\delta}(\poly(n))$, with
$N = O_{b,\delta}(\poly(n))$, such that
\begin{equation}\label{eq:targets}
  \begin{aligned}
    w &\le \delta n + O_{b,\delta}(1),\\
    \mu\log_2(2B+1) &\le \delta n + O_{b,\delta}(1),\\
    M\rho &\le \delta Qn.
  \end{aligned}
\end{equation}
Then Theorem~\ref{thm:bounded} holds for this $b$.
\end{corollary}

\begin{proof}
Here $q \le \delta n$. Since $0 < \delta \le 1$, the binomial theorem
gives
\[
  \sum_{j=0}^{\min(q,n)} \binom{n}{j}2^j
  \le \delta^{-q}\sum_{j=0}^n \binom{n}{j}(2\delta)^j
  \le \delta^{-\delta n}(1+2\delta)^n.
\]
Lemma~\ref{lem:recovery} bounds the time by
\[
  O_{b,\delta}\!\left(
    2^{n(2\delta+\delta\log_2(1/\delta)+\log_2(1+2\delta))}
    \poly(n)
  \right).
\]
The exponential rate tends to zero with $\delta$, so it can be made
smaller than any prescribed $\alpha > 0$. Adding the input preprocessing
cost gives the $\poly(n+m)$ factor in Theorem~\ref{thm:bounded}.
\end{proof}

The second bound in~\eqref{eq:targets} concerns the ranges of the
measurements as well as their number. A single integer linear form,
such as $\sum_i 2^{i-1}x_i$, can encode the entire Boolean assignment.
Thus controlling the number of measurements alone does not suffice;
their ranges must also be controlled.

\section{Balanced labels}\label{sec:balance}

Fix an occurrence bound $b \ge 1$ and a formula after the preprocessing
in Section~\ref{sec:intro}, with at least one clause and no empty clause.
An \emph{incidence} is a pair $(e,v)$ with $v \in I_e$; their number is
$M = \sum_e |I_e| \le bn$.

Fix an integer $s \ge 6$ independently of $n$, and use $Q = s^6$
designated points. The parameter choice is explained in
Section~\ref{sec:conclusion}.
Let $\mathcal A = [s]^Q$, with $\Lambda = s^Q$ elements. Assign a label
vector $d_e \in \mathcal A$ to each clause and $a_v \in \mathcal A$ to
each variable. At designated point $t \in [Q]$, variable $v$ belongs to
group $a_v(t)$ and clause $e$ is assigned to group $d_e(t)$.
The incidence label is the pair $(a_v,d_e)$, with $D = \Lambda^2$
possible values. Balancing the variable labels makes the groups small;
balancing incidence labels allows coordinate swaps after bounded
padding.

\begin{lemma}\label{lem:balance}
In polynomial time one can assign labels so that each variable label
occurs $n/\Lambda + O_{b,s}(1)$ times and each incidence label occurs
$M/D + O_{b,s}(1)$ times.
\end{lemma}

\begin{proof}
For each clause size, distribute clauses cyclically among the vectors
in $\mathcal A$. If $M_d$ counts incidences in clauses with label $d$,
then $M_d = M/\Lambda + O(1)$, with error at most $1+2+3 = 6$.
Classify each variable by the multiset of labels on its incident clauses,
including the empty multiset for unused variables. There are at most
$(\Lambda+1)^b$ types. For any clause label $d$, every variable of a
given type has the same number of incidences with clauses labeled $d$.
Distributing the variables of each type cyclically among $\mathcal A$
therefore balances all these incidence counts at once. A type $\kappa$
with $n_\kappa$ variables contributes $n_\kappa/\Lambda + O(1)$ to each
variable label. Summing proves the first bound. If $\nu_{\kappa,d}$ is
the multiplicity of $d$ in type $\kappa$, the incidence count for label
$(a,d)$ is
\[
  \sum_\kappa \nu_{\kappa,d}
  \bigl(n_\kappa/\Lambda + O(1)\bigr)
  = M_d/\Lambda + O_{b,s}(1)
  = M/D + O_{b,s}(1).
\]
For fixed $b,s$ the numbers of labels and types are constant, so the
assignments take polynomial time.
\end{proof}

We give every incidence label the same number of positions so that
coordinate swaps preserve the coordinate set. Write $n_{ad}$ for the
number of incidences with label $(a,d)$ and put
$h = \max_{a,d}n_{ad}$. Place those incidences in positions
$(a,d,1),\ldots,(a,d,n_{ad})$; the remaining positions
$(a,d,n_{ad}+1),\ldots,(a,d,h)$ are padding.
Thus the coordinate set is
\[
  \Omega = \mathcal A \times \mathcal A \times [h],
  \qquad
  |\Omega| = Dh = M + O_{b,s}(1).
\]
For $\omega = (a,d,r)$ write $a_\omega = a$ and $d_\omega = d$.
Define $\zeta(x) \in \Q^\Omega$ by placing $x_v$ at the incidence
position of $(e,v)$ and zero at each padding position. No Boolean
variables are added. Exactly $\Lambda/s$ label vectors have any
prescribed value at coordinate $t$. Lemma~\ref{lem:balance} therefore
gives $|\mathcal V_{t,g}| = n/s + O_{b,s}(1)$ for the groups
$\mathcal V_{t,g} = \{v:a_v(t)=g\}$, $g \in [s]$.
Unused variables remain in these groups and contribute their factors
of $2$ through the local sums.

\section{The tensor construction}\label{sec:construction}

Use the groups and clause assignments from Section~\ref{sec:balance},
with designated points $1,\ldots,Q$. We first identify a sufficient
operator decomposition, then construct it using swaps.

\subsection{From a decomposition to a deformation}

Call a linear operator $A$ on $\Q^\Omega$ \emph{local at $t$} if, at each
incidence position $\omega$ of clause $e$, the form
$(A\zeta(x))_\omega$ depends only on variables in group $d_e(t)$.
Linear combinations of operators local at $t$ remain local at $t$.
We will decompose the identity into such operators and an exact remainder
$\Delta$, called the \emph{residual operator}. Its value
$\Delta\zeta(x)$ is the \emph{residual vector}: the correction needed to
recover $\zeta(x)$ from the other terms.

\begin{lemma}\label{lem:decomposition}
Suppose we have an exact decomposition into linear operators on
$\Q^\Omega$,
\begin{equation}\label{eq:decomposition}
  I = \Delta
  + \sum_{\substack{S \subseteq [Q]\\|S| \le \rho}}\gamma_S A_S,
\end{equation}
where $\gamma_S \in \Q$, each $A_S$ is local at every $t \notin S$,
and $\Delta\zeta(x)$ is determined at each point by bounded integer
measurements, each supported in one group. Then
\begin{equation}\label{eq:general-deformation}
  P(T) = \Delta
  + \sum_{|S| \le \rho}\gamma_S
  \prod_{t \in S}\left(1-\frac{T}{t}\right)A_S
\end{equation}
defines forms $L_{ev}(T,x) = (P(T)\zeta(x))_\omega$, where $\omega$ is
the position of $(e,v)$, with degree at most $\rho$,
$L_{ev}(0,x) = x_v$, and separation after fixing the measurements.
\end{lemma}

\begin{proof}
Every multiplier equals $1$ at zero, so $P(0) = I$ and
$L_{ev}(0,x) = x_v$. At $T = t$, the terms with $t \in S$ vanish, making
$P(t)-\Delta$ local at $t$. Specifying the measurements determines the
residual vector $\Delta\zeta(x)$ and gives the separation condition for
the input forms. Also $\deg P \le \rho$.
\end{proof}

It remains to construct a decomposition with few possible locality
failures per summand and measurements satisfying
Corollary~\ref{cor:rate}.

\subsection{Why swaps give the decomposition}

For each fixed position number $r$, pair the coordinates $a(t)$ and
$d(t)$ of the two labels. This identifies
\[
  \Q^{\mathcal A \times \mathcal A}
  \cong \bigl(\Q^s \otimes \Q^s\bigr)^{\otimes Q}.
\]
For $t \in [Q]$, let $\Pi_t$ exchange $a(t)$ and $d(t)$, leaving all
other coordinates and $r$ unchanged. At an incidence position of clause
$e$, this permutation reads a position whose variable label has $t$th
coordinate $d_e(t)$. If that position contains a variable, the variable
belongs to the assigned group; if it is padding, the value is zero.
Thus $\Pi_t$ is local at $t$. Swapping other coordinate pairs does not
change this $t$th coordinate, so it preserves that property.

The swaps commute and satisfy $\Pi_t^2 = I$. Write
$\Pi_S = \prod_{t \in S}\Pi_t$, with $\Pi_\varnothing = I$, and put
$V = \Pi_{[Q]}$. The full swap is local at every designated point, but
feeding $V\zeta(x)$ to the clauses generally gives them values of other
variables or padding zeros. It therefore cannot replace the original
inputs. Its usefulness comes from the identity
\[
  V\Pi_S = \Pi_{[Q]\setminus S}.
\]
This operator performs every swap except those in $S$, and is local at
every designated point outside $S$. Here the designated point $T = t$
corresponds to coordinate pair $t$: the multiplier $1-T/t$ cancels each
term that omits that swap and may therefore fail to be local there.
Consequently, multiplying a polynomial of total degree at most $\rho$
in the swaps by $V$ gives a linear combination of operators with at most
$\rho$ possible locality failures each. It remains to find such a
polynomial whose product with $V$ agrees with the identity on a subspace
of small codimension. The complementary components will supply the
measurements. The bounds below require their proportion to be $o(1/Q)$,
since each measurement value uses $O(Q)$ bits.

For one coordinate pair, the standard vectors $\mathbf b_{ij}$ of
$\Q^{[s]\times[s]}$ give the orthogonal eigenbasis
\[
  \mathbf b_{ii}\ (i \in [s]),
  \qquad
  \mathbf b_{ij}+\mathbf b_{ji},
  \quad
  \mathbf b_{ij}-\mathbf b_{ji}\ (1 \le i < j \le s).
\]
The eigenvalues of the swap are respectively $+1,+1,-1$.
The antisymmetric vectors comprise $s(s-1)/2$ of the $s^2$ basis vectors,
a proportion $p = (s-1)/(2s)$. Tensor this basis over the $Q$ coordinate
pairs and take a copy for each $r \in [h]$, obtaining a common eigenbasis
$\mathcal H$ for all swaps. Set
\[
  W = \frac{1}{2}\sum_{t=1}^Q(I-\Pi_t).
\]
On a basis vector with $k$ antisymmetric factors, $V$ multiplies the
$Q$ swap eigenvalues and therefore acts by $(-1)^k$. Each summand
$(I-\Pi_t)/2$ acts by $1$ on an antisymmetric factor and by $0$ otherwise,
so $W$ acts by $k$. A uniformly chosen tensor basis vector chooses its
factors independently, each antisymmetric with probability $p$.
Hence $k \sim \Bin(Q,p)$, with standard deviation at most $\sqrt Q/2$.
Set $R = s^5$ and choose the \emph{central window}
\[
  k_0 = \lfloor Qp-(R-1)/2 \rfloor,
  \qquad
  I_0 = \{k_0,\ldots,k_0+R-1\}.
\]
This window contains the values of $k$ for most basis vectors, yet
$R/Q = 1/s$ is small. Let $f \in \Q[\tau]$ be the unique polynomial of
degree less than $R$ with $f(k) = (-1)^k$ for $k \in I_0$, and put
$K = Vf(W)$. Then $K$ is the identity on the span of those basis vectors.
A term in $W^j$ is a product of at most $j$ swaps; cancelling repeated
swaps by $\Pi_t^2 = I$ cannot increase that number. Thus we can expand
$f(W) = \sum_{|S|<R}\gamma_S\Pi_S$. Multiplication by $V$ gives the
exact decomposition
\[
  I = (I-K) + \sum_{|S|<R}\gamma_S\Pi_{[Q]\setminus S}.
\]
Here the residual operator is $I-K$, and its value is
$\zeta(x)-K\zeta(x)$. The identity holds for any polynomial $f$ of degree
less than $R$; the choice of $f$ makes this residual vector depend on
few basis components. Following~\eqref{eq:general-deformation}, define
\begin{equation}\label{eq:forms}
  P(T) = (I-K)
  + \sum_{|S|<R}\gamma_S
  \prod_{t \in S}\left(1-\frac{T}{t}\right)\Pi_{[Q]\setminus S}.
\end{equation}
At the incidence position $\omega$ of $(e,v)$, the output form is
$L_{ev}(T,x) = (P(T)\zeta(x))_\omega$.

\paragraph{Measurements.}
We must determine the residual vector $(I-K)\zeta(x)$ using measurements
supported in individual variable groups. There are two steps.

First, call a vector $\mathbf u \in \mathcal H$ \emph{exceptional} if
its number of antisymmetric factors lies outside $I_0$. The operator
$I-K$ kills every nonexceptional basis vector. Since the basis is
orthogonal, the inner products
$m_{\mathbf u}(x) = \langle\mathbf u,\zeta(x)\rangle$
for exceptional $\mathbf u$ determine the residual vector:
\[
  (I-K)\zeta(x)
  =
  \sum_{\mathbf u\text{ exceptional}}
  \frac{m_{\mathbf u}(x)}{\langle\mathbf u,\mathbf u\rangle}
  (I-K)\mathbf u.
\]
All vectors and denominators on the right are fixed by the construction;
only the values $m_{\mathbf u}(x)$ depend on the assignment.

Second, each $m_{\mathbf u}$ may involve more than one variable group.
Fixing its value could couple assignments in those groups, preventing
the count from factoring. At each designated point $t$, write
$m_{\mathbf u}(x) = \sum_{v=1}^n\alpha_{\mathbf u,v}x_v$ and split it as
\[
  m_{\mathbf u}(x) = \sum_{g \in [s]}m_{\mathbf u,t,g}(x),
  \qquad
  m_{\mathbf u,t,g}(x)
  = \sum_{v \in \mathcal V_{t,g}}\alpha_{\mathbf u,v}x_v.
\]
Use the nonzero forms $m_{\mathbf u,t,g}$ as the measurements.
Their values determine $m_{\mathbf u}$ by addition, while each imposed
constraint involves only one group.

This splitting creates at most two measurements per exceptional vector
at each designated point. Indeed, the $t$th tensor factor of $\mathbf u$
is $\mathbf b_{ii}$ or $\mathbf b_{ij}\pm\mathbf b_{ji}$, so every
position in its support has first-label coordinate $i$ or $j$.
Every variable occupying such a position therefore belongs to group $i$
or $j$. Supply these measurements and the forms $L_{ev}$ to the recovery
algorithm, with factor assignments $g_t(e) = d_e(t)$.

\subsection{Separation and parameter bounds}

The tensor basis controls both the number and the ranges of the
measurements, giving the following bounds.

\begin{lemma}\label{lem:forms}
The preceding procedure constructs a separated deformation in polynomial
time for fixed $b,s$, admitting parameter bounds
\[
  \begin{gathered}
    \rho = R-1,
    \qquad Q = s^6,
    \qquad w \le n/s + O_{b,s}(1),\\
    \mu \le \frac{128bn}{s^8} + O_{b,s}(1),
    \qquad B = 2^Q.
  \end{gathered}
\]
Its size parameter satisfies $N = O_{b,s}(n\log(n+2))$.
\end{lemma}

\begin{proof}
Since $s \ge 6$, we have $p \in [5/12,1/2]$, $Q \ge 6R$, and $R \ge 6$.
These inequalities imply $I_0 \subseteq [0,Q]$ and that $I_0$ contains
every integer within $R/4$ of $Qp$.

Each tensor factor has entries in $\{0,\pm1\}$ and at most two nonzero
entries. Thus every $\mathbf u \in \mathcal H$ has entries in
$\{0,\pm1\}$ and at most $2^Q$ nonzero entries. Replacing incidence
coordinates by variables can merge coefficients, and padding contributes
zero; neither operation increases their sum of absolute values.
Restricting to one group cannot increase it either. Every measurement
therefore has integer coefficients with absolute sum at most $2^Q$, so
its value on a Boolean assignment lies in $[-2^Q,2^Q]$.
The measurements determine the residual vector by the orthogonal
expansion above. Lemma~\ref{lem:decomposition} now gives $P(0) = I$,
$\deg P \le R-1$, and separation at every designated point.

To count the exceptional vectors, use $k \sim \Bin(Q,p)$
(the probability only counts basis vectors; the construction is
deterministic). Let $Y_t$ be the indicator that the $t$th tensor factor
is antisymmetric, minus $p$. The variables $Y_t$ are independent and
centered. Since $\E Y_t^4 \le \E Y_t^2 \le 1/4$,
\[
  \begin{aligned}
    \E(k-Qp)^4
    &= \sum_t \E Y_t^4
       + 6\sum_{t<t'}\E Y_t^2\,\E Y_{t'}^2\\
    &\le \frac{Q}{4} + \frac{6}{16}\binom{Q}{2}
     \le \frac{Q^2}{4}.
  \end{aligned}
\]
Every exceptional vector has $|k-Qp| \ge R/4$. Applying Markov's
inequality to $(k-Qp)^4$ bounds the proportion $\eta$ of such vectors:
\begin{equation}\label{eq:tail}
  \eta
  \le \Pr(|k-Qp| \ge R/4)
  \le \frac{64Q^2}{R^4}
  = \frac{64}{s^8}.
\end{equation}
The two-group support established above gives
$\mu \le 2\eta|\Omega| \le 128bn/s^8 + O_{b,s}(1)$.
The group-size bound follows from Lemma~\ref{lem:balance}.

Every operator acts separately on the $D$ coordinates with a given
position number. For fixed $s$, its coefficients belong to a fixed
finite set of rationals. Each input form involves at most $D$ positions,
and each measurement arises from at most $2^Q$ positions. There are
$O_{b,s}(n)$ forms and measurements over all points. Sparse encoding,
including variable indices, uses $O_{b,s}(n\log(n+2))$ bits; the
augmentation in $N$ has the same bound. The construction takes
$O_{b,s}(\poly(n))$ time.
\end{proof}

\section{The rate and alternative constructions}\label{sec:conclusion}

The bounds just proved make each exponential rate arbitrarily small.

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
Lemma~\ref{lem:forms} gives
\[
  \begin{aligned}
    w &\le \frac{n}{s} + O_{b,s}(1),\\
    \mu\log_2(2B+1) &\le \frac{256bn}{s^2} + O_{b,s}(1),\\
    \frac{M\rho}{Q} &\le \frac{bn}{s}.
  \end{aligned}
\]
For the middle bound, use $\log_2(2B+1) \le Q+2 \le 2s^6$.
Given $\delta \in (0,1]$, choose an integer
$s \ge \max\{6,256b/\delta\}$. All three bounds
in~\eqref{eq:targets} follow, so Corollary~\ref{cor:rate} applies.
\end{proof}

The construction requires both $R/Q \to 0$, to reduce the Taylor order,
and $\eta Q \to 0$, to reduce the logarithm of the cost of enumerating
measurement values relative to $n$. A second-moment estimate gives only
$\eta Q = O(Q^2/R^2)$, which does not establish the second requirement
when $R/Q \to 0$. The fourth moment gives $\eta Q = O(Q^3/R^4)$, allowing
$Q^{3/4} = o(R)$ and $R = o(Q)$. These limits concern $s \to \infty$;
each algorithm fixes $s$ independently of $n$. With $Q = s^6$ and
$R = s^5$, $R/Q = 1/s$ and $Q^3/R^4 = s^{-2}$.

The interpolation of parity used to construct $f$ has a direct antecedent
in Alman and Williams~\cite[Section~2 and Lemma~3.1]{AW}.
Their interpolation lemma prescribes a symmetric function's values on
consecutive Hamming layers, without any distributional assumption.
Their Section~2 applies this to a central window containing most inputs
under the uniform distribution on the Boolean cube. Here the relevant
distribution is instead $p$-biased: the Boolean coordinates are the
eigenvalues $\theta_t \in \{0,1\}$ of the projections
$\Theta_t = (I-\Pi_t)/2$, and parity is $(-1)^{\sum_t\theta_t}$.
Alman and Williams also construct probabilistic polynomials with
per-input correctness guarantees~\cite[Theorem~1.2]{AW}; here a fixed
interpolant suffices because we retain the exceptional components
exactly. Their later work on Walsh--Hadamard matrix rigidity uses the
same interpolation lemma to represent parity on an interval of inner
products~\cite[Lemmas~3.1--3.2]{AW17}. Our exceptional set consists of
basis vectors rather than matrix entries.

Corollary~\ref{cor:rate} also in principle permits other constructions.
In this tensor basis, a rational polynomial
$\psi(\theta_1,\ldots,\theta_Q)$ agreeing with parity outside a proportion
$\eta$ of the product distribution with independent coordinates
satisfying $\Pr(\theta_t = 1) = p$ can replace $f(\sum_t\theta_t)$.
The operator $V\psi(\Theta_1,\ldots,\Theta_Q)$ fixes every basis vector
on which $\psi$ agrees with parity; the remaining basis vectors supply
the measurements. Its expansion in swaps has at most $\deg\psi$
possible locality failures per term. Thus it suffices that
$\deg\psi/Q \to 0$ and $\eta Q \to 0$, with the stated polynomial
construction time and data size. A different representation may replace
both the swaps and the basis, but must supply its own group-supported
measurements satisfying the number and range bounds of
Corollary~\ref{cor:rate}.

\end{document}